\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Subfactors of index less than 4: a short proof of Ocneanu's classification},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\CC}{\mathbb C}

\newcommand{\eps}{\varepsilon}
\newcommand{\ot}{\otimes}
\newcommand{\TL}{\mathrm{TL}}
\newcommand{\TLJ}{\mathrm{TLJ}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cE}{\mathcal E}
\newcommand{\cu}{\cup}
\newcommand{\ca}{\cap}
\newcommand{\cun}[1]{\cup^{(#1)}}
\newcommand{\can}[1]{\cap^{(#1)}}
\DeclareMathOperator{\Tr}{Tr}

\title{Subfactors of index less than \(4\):\\ a short proof of Ocneanu's classification}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
By a theorem of Jones the index of a subfactor is \(4\cos^2(\pi/h)\) with an integer \(h\ge3\), if it is less than \(4\). Ocneanu announced in 1988 which subfactors of the hyperfinite factor of type \(\mathrm{II}_1\) have such an index: there is one for each of the graphs \(A_n\) and \(D_{2n}\) with \(n\ge2\), there are two for \(E_6\) and two for \(E_8\), and there is none for \(D_{2n+1}\) and \(E_7\). The first proofs are spread over several papers, and Goto derived the theorem for all graphs from Ocneanu's classification of the connections on the Dynkin diagrams. We give a short proof, which also treats all graphs together. Below the index \(4\) the standard invariant is generated by the Jones projections and at most one more element \(S\). A calculation with Kauffman's bracket shows that all strands of a diagram can be pulled over \(S\). Then the rotation of \(S\) excludes \(D_{2n+1}\) and \(E_7\), and the uniqueness follows by the evaluation of closed diagrams. For the existence only one commutation relation has to be checked, on the paths of the graph, and it follows from the eigenvalues of a crossing. The step from the invariant to the subfactor is a theorem of Popa.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(N\subseteq M\) be factors of type \(\mathrm{II}_1\) with finite index \([M:N]\). Jones \cite{Jon83} proved that \([M:N]=4\cos^2(\pi/h)\) with an integer \(h\ge3\), if \([M:N]<4\). In this case the principal graph of \(N\subseteq M\) has the norm \([M:N]^{1/2}<2\), and so it is one of the Coxeter graphs \(A_n\), \(D_n\), \(E_6\), \(E_7\), \(E_8\) with the Coxeter number \(h\). Let \(R\) be the hyperfinite factor of type \(\mathrm{II}_1\). Two subfactors \(N\subseteq M\) and \(P\subseteq Q\) are called isomorphic if there is an isomorphism of \(M\) onto \(Q\) that carries \(N\) onto \(P\). Let \(M^c\) be the algebra \(M\) with the multiplication \((\lambda,x)\mapsto\bar\lambda x\) by complex numbers.

\begin{maintheorem}[Ocneanu]\label{thm:A}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(N\subseteq M\) are factors of type \(\mathrm{II}_1\) with \([M:N]<4\), then the principal graph is \(A_n\) or \(D_{2n}\) with \(n\ge2\), \(E_6\) or \(E_8\).
\item For each of the graphs \(A_n\) and \(D_{2n}\) with \(n\ge2\) there is a subfactor of \(R\) with this principal graph, and it is unique up to isomorphism. For each of the graphs \(E_6\) and \(E_8\) there are exactly two subfactors of \(R\) up to isomorphism. If one of them is \(N\subseteq M\), then the other one is \(N^c\subseteq M^c\).
\end{enumerate}
\end{maintheorem}

Ocneanu announced this theorem in \cite{Ocn88}, with an outline of a proof. He describes a subfactor of finite depth by a system of unitary matrices on its principal graph, a connection, and this connection has to be flat. The subfactors with the graph \(A_n\) are those of Jones \cite{Jon83}, see also \cite{GHJ89}; that there are no others is a theorem of Popa, \cite[Corollary~6.7]{Pop90}, see \cite[Section~4]{Kaw95}. Kawahigashi \cite{Kaw95} determined the connections on all the graphs \(A_n\), \(D_n\) and \(E_n\). He proved that they are flat for \(D_{2n}\) and not flat for \(D_{2n+1}\) and \(E_7\), and that for each of the graphs \(E_6\) and \(E_8\) there are two subfactors or none. Bion-Nadal \cite{BiN91} constructed a subfactor for \(E_6\) and Izumi \cite{Izu94} for \(E_8\). Izumi \cite{Izu91} and Sunder and Vijayarajan \cite{SuV93} excluded \(D_{2n+1}\) and \(E_7\) by the dimensions and the fusion rules of the bimodules. The step from the invariant to the subfactor is Popa's theorem \cite{Pop90}. Xu \cite{Xu98} obtained the subfactors for \(E_6\) and \(E_8\) from conformal inclusions. In 1995 Ocneanu classified all irreducible connections between two Dynkin diagrams with the help of his double triangle algebras \cite{Ocn00}. Goto \cite{Got10} gives the details. From the global indices and the fusion rules of these connections he derives which of the connections on the graphs \(A_n\), \(D_n\) and \(E_n\) are flat, and so he gets another proof of the theorem for all graphs (Corollaries~5.13 and~5.14 in the version of 1999).

In the language of planar algebras a large part of the theorem is due to Jones. In \cite[Theorem~4.2.13]{Jon21} he excluded \(D_{2n+1}\) and \(E_7\) by the eigenvalues of the rotation. In \cite[Theorem~8.11]{Jon01} he constructed two planar algebras for each of the graphs \(E_6\) and \(E_8\), which are complex conjugate to each other. That there are no others is shown for \(E_8\) in \cite[Theorem~8.24]{Jon01}; the case \(E_6\) is left to the reader there. Morrison, Peters and Snyder \cite{MPS10} described the planar algebras for \(D_{2n}\) by generators and relations. Kirillov and Ostrik \cite{KiO02} proved the corresponding theorem on commutative algebras in the category of representations of \(U_q(\mathfrak{sl}_2)\) at a root of unity. In the survey \cite[Section~3.1]{JMS14} the proof of the theorem consists of references to \cite{Ocn88,GHJ89,BiN91,Izu91,Izu94,Kaw95}. The present paper gives a proof of about ten pages that starts from the facts on the diagrams of Temperley, Lieb and Jones and from the theorems of Jones, of Pimsner and Popa, and of Popa.

\subsection*{The idea of the proof}

We describe the standard invariant of \(N\subseteq M\) by planar diagrams. The diagrams of Temperley and Lieb belong to every subfactor. If the principal graph is not \(A_n\), then there is a smallest number \(k\) for which the invariant has an element \(S\) with \(k\) legs that is not a combination of such diagrams. The graph shows that \(S\) is unique up to a factor and that nothing new occurs up to the number \(k+2\). So there must be a formula for the element that arises from \(S\) if one draws a line on its other side. Such formulas are known as jellyfish relations \cite[Section~4.2.3]{JMS14}. Here the formula has two unknown coefficients. If one applies it twice to a strand that turns back, one gets two linear equations for the products of the coefficients, and these equations leave only two possibilities: the strand passes over all legs of \(S\), or it passes under all of them. This is Section~\ref{sec:transparency}.

Everything else follows from this. If \(S\) is turned around by \(360\) degrees, it has to come back to itself. This gives the condition that \(k(k+2)/4h\) is an integer, which is the condition of Jones \cite[Theorem~4.2.13]{Jon21} in another form. It is satisfied for \(D_{2n}\), \(E_6\) and \(E_8\) and not for \(D_{2n+1}\) and \(E_7\). In a closed diagram with several \(S\) one can pull all of them to the left side. Then two neighbours are joined by at least \(k/2\) strands, and a quadratic equation for \(S\) removes one of them. This shows the uniqueness. For the existence we start from the paths on the graph and use the same crossings to define an endomorphism \(\sigma\) of a hyperfinite factor \(M\). The subfactor is \(\sigma(M)\subseteq M\), and its higher relative commutants are the algebras of the operators on the paths.

That a strand can be pulled over \(S\) was found by Jones \cite[8.6 to 8.11]{Jon01} for \(E_6\) and \(E_8\). He takes \(S\) from the loops on the graph and uses this property to show that the planar algebra generated by \(S\) has the right graph. Morrison, Peters and Snyder \cite[Theorem~3.2]{MPS10} proved it for \(D_{2n}\), and Bigelow \cite[Lemma~3.1]{Big10} used it for generators and relations in the cases \(E_6\) and \(E_8\). In these papers it is derived from the eigenvalue of the rotation, from a presentation or from the known subfactors. Here it follows from the principal graph alone, and the eigenvalue of the rotation is a consequence. The quadratic equation for \(S\) is the one in \cite[proof of Theorem~8.24]{Jon01}, and closed diagrams are evaluated as in \cite{MPS10} and \cite[Lemmas~4.2 and~4.3]{Big10}. If a paper is on the arXiv, we use the numbers of the theorems and sections in the arXiv version.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. The proof has not yet been reviewed and understood in full by a human reader.

\section{Diagrams}\label{sec:diagrams}

Let \(h\ge3\) be an integer, \(\delta=2\cos(\pi/h)\) and \([j]=\sin(j\pi/h)/\sin(\pi/h)\).

\subsection{The algebras of Temperley, Lieb and Jones}

For \(m\equiv n\) modulo \(2\) let \(\TL(m,n)\) be the complex vector space with the following basis: the planar diagrams that join \(m\) points on a lower line and \(n\) points on an upper line in pairs by arcs without crossings. For \(t\in\TL(m,n)\) and \(s\in\TL(n,l)\) the product \(st\in\TL(m,l)\) is obtained by putting \(s\) on top of \(t\) and replacing closed curves by the factor \(\delta\). In \(s\ot t\) the diagram \(s\) stands on the left of \(t\), and \(t^*\) is the reflection of \(t\) at a horizontal line, with the conjugate coefficients. Let \(1_n\) be the unit of \(\TL(n,n)\). We write \(\cu\in\TL(0,2)\) and \(\ca=\cu^*\in\TL(2,0)\) for the diagrams with one arc, \(\cun m\in\TL(0,2m)\) and \(\can m=(\cun m)^*\) for \(m\) arcs inside each other, \(\ca_i=1_{i-1}\ot\ca\ot1_{n-i-1}\in\TL(n,n-2)\), \(e=\cu\ca\) and \(e_i=1_{i-1}\ot e\ot1_{n-i-1}\in\TL(n,n)\) for \(1\le i<n\). Then \(e_i^2=\delta e_i\), and \((\ca\ot1)(1\ot\cu)=1_1\).

For \(0\le j\le h-1\) there is a projection \(p_j\in\TL(j,j)\), the projection of Jones and Wenzl, with \(\ca_ip_j=0\) for \(1\le i<j\), such that \(p_j-1_j\) is a combination of diagrams that contain an arc between two lower points and an arc between two upper points. We have \(p_{j+1}=p_j\ot1-\frac{[j]}{[j+1]}(p_j\ot1)e_j(p_j\ot1)\) for \(1\le j\le h-2\). If the ends of \(p_j\) are joined by \(j\) arcs outside of it, then one gets the number \([j+1]\); this is \(0\) for \(j=h-1\). Let \(\TLJ\) be the quotient of \(\TL\) by the smallest ideal that contains \(p_{h-1}\), where an ideal is supposed to be stable under products and tensor products with arbitrary diagrams. We shall use the following facts; see \cite{Jon83}, \cite{Wen87}, \cite{GHJ89}, \cite{KaL94}. The numbers \(l\), \(l_i\), \(a\) and \(b\) in \textup{(F1)} to \textup{(F3)} are at most \(h-2\).
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item \(\TLJ\) is a \(C^*\)-category: if \(t\in\TLJ(m,n)\) and \(t^*t=0\), then \(t=0\). For \(t\in\TLJ(l,n)p_l\) the product \(t^*t\) is a multiple of \(p_l\).
\item Every \(1_n\) is a finite sum \(\sum_it_ip_{l_i}t_i^*\) with \(t_i\in\TLJ(l_i,n)\).
\item The space \((p_a\ot p_b)\TLJ(l,a+b)p_l\) has the dimension \(1\) if \(|a-b|\le l\le\min(a+b,\,2(h-2)-a-b)\) and \(l\equiv a+b\) modulo \(2\), and the dimension \(0\) otherwise.
\end{enumerate}

\subsection{Crossings}

Let \(A\) be a complex number with
\begin{equation}\label{e:A}
A^2=-e^{i\pi/h}\qquad\text{or}\qquad A^2=-e^{-i\pi/h}.
\end{equation}
Then \(|A|=1\) and \(-A^2-A^{-2}=\delta\). The two possibilities are exchanged if \(A\) is replaced by \(A^{-1}\). Let
\[
g=A\,1_2+A^{-1}e\in\TL(2,2).
\]
Then \(g^*=A^{-1}1_2+A\,e=g^{-1}\). We draw \(g\) as a crossing, in which the strand that goes from the lower left to the upper right lies above the other one, and \(g^*\) as the crossing in which it lies below (Figure~\ref{f:crossing}). By a theorem of Kauffman \cite{Kau87} diagrams with crossings can be moved as if they were made of strings in space, that is, the strands can be pulled above and below each other and above and below all other parts of a diagram, as long as no strand is twisted. A twist gives a factor:
\begin{equation}\label{e:twist}
g\,\cu=-A^{-3}\cu,\qquad\ca\,g=-A^{-3}\ca,
\end{equation}
because \(A+A^{-1}\delta=-A^{-3}\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line width=.7pt,scale=.8]
\begin{scope}
\draw (1,0)--(0,1.2);
\draw[white,line width=5pt] (0,0)--(1,1.2);
\draw (0,0)--(1,1.2);
\node at (1.6,.6) {\(=\ A\)};
\draw (2.3,0)--(2.3,1.2); \draw (2.9,0)--(2.9,1.2);
\node at (3.8,.6) {\(+\ A^{-1}\)};
\draw (4.7,0) .. controls (4.7,.5) and (5.3,.5) .. (5.3,0);
\draw (4.7,1.2) .. controls (4.7,.7) and (5.3,.7) .. (5.3,1.2);
\end{scope}
\begin{scope}[xshift=8.6cm]
\draw (2.6,0) .. controls (2.4,.5) and (.0,.6) .. (-.2,1.2);
\foreach \x in {0,.4,.8,1.2} {\draw[white,line width=4pt] (\x,0) .. controls (\x,.5) and (\x+.8,.7) .. (\x+.8,1.2);}
\foreach \x in {0,.4,.8,1.2} {\draw (\x,0) .. controls (\x,.5) and (\x+.8,.7) .. (\x+.8,1.2);}
\node at (3.6,.6) {\(=\ c_{4,1}\)};
\end{scope}
\end{tikzpicture}
\caption{The crossing \(g\), and four strands that cross over one strand}\label{f:crossing}
\end{figure}

Let \(c_{m,n}\in\TL(m+n,m+n)\) be the diagram in which the first \(m\) strands go to the right, parallel to each other and above the other \(n\) strands, which go to the left. So \(c_{1,1}=g\) and \(c_{1,k}=g_kg_{k-1}\cdots g_1\) with \(g_i=A+A^{-1}e_i\). These elements are unitary, and
\begin{gather}
c_{m',n'}(s\ot t)=(t\ot s)c_{m,n}\qquad(s\in\TL(m,m'),\ t\in\TL(n,n')),\label{e:natural}\\
c_{m+m',n}=(c_{m,n}\ot1_{m'})(1_m\ot c_{m',n}),\qquad c_{m,n+n'}=(1_n\ot c_{m,n'})(c_{m,n}\ot1_{n'}).\label{e:hexagon}
\end{gather}
Let \(c^-_{m,n}\) be the diagram in which the first \(m\) strands pass below the others. It arises from \(c_{m,n}\) if \(A\) is replaced by \(A^{-1}\) in the expansion of all crossings.

\begin{lemma}\label{l:crossings}
Let \(2\le k\le h-2\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let \(u=(p_k\ot1)(1\ot p_k)\) and \(v=(p_k\ot1)e_ke_{k-1}\cdots e_1(1\ot p_k)\). Then
\[
c_{1,k}(1\ot p_k)=A^ku+A^{-k}v,\qquad c^-_{1,k}(1\ot p_k)=A^{-k}u+A^kv .
\]
If \(k\le h-3\), then these two elements form a basis of \((p_k\ot1)\TLJ(k+1,k+1)(1\ot p_k)\). If \(k=h-2\), then this space has the dimension \(1\) and is spanned by \(c_{1,k}(1\ot p_k)\).
\item Let \(a=(1_k\ot\cu)p_k\) and \(b=(p_k\ot1_2)(1_{k-1}\ot\cu\ot1)p_k\). Then
\[
\begin{aligned}
(c_{1,k}\ot1)(1\ot c_{1,k})(\cu\ot1_k)p_k&=a,\\
(c_{1,k}\ot1)(1\ot c^-_{1,k})(\cu\ot1_k)p_k&=A^{2k}a+A^{-2}(A^{2k}-A^{-2k})\,b .
\end{aligned}
\]
If \(k\le h-3\), then \(a\) and \(b\) are linearly independent in \(\TLJ(k,k+2)\).
\item \(p_k(1_k\ot\ca)(1\ot c_{1,k})(\cu\ot1_k)p_k=-A^{-k-2}p_k\).
\item If \(0\le j\le h-2\) and \(s\in(p_j\ot p_j)\TLJ(l,2j)p_l\), then
\[
c_{j,j}s=(-1)^{(2j-l)/2}A^{\,l(l+2)/2-j(j+2)}\,s .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{e:natural} \(c_{1,k}(1\ot p_k)=(p_k\ot1)c_{1,k}(1\ot p_k)\). We multiply out \(c_{1,k}=(A+A^{-1}e_k)\cdots(A+A^{-1}e_1)\) and get a term for every subset \(I\) of \(\{1,\dots,k\}\), the product of the \(e_i\) with \(i\in I\) in decreasing order. Let \(I\) be neither empty nor the whole set. If \(1\notin I\), then the smallest element \(i\) of \(I\) is at least \(2\), \(e_i\) stands on the right, and \(e_i(1\ot p_k)=0\). If \(1\in I\), then there is an \(i<k\) with \(1,\dots,i\in I\) and \(i+1\notin I\). Then \(e_i\) commutes with all factors on its left, and \((p_k\ot1)e_i=0\). So only the two terms in (a) remain. The formula for \(c^-_{1,k}\) is obtained by the exchange of \(A\) and \(A^{-1}\). A diagram \(d\) with \((p_k\ot1)d(1\ot p_k)\ne0\) has no arc between two of the last \(k\) lower points and none between two of the first \(k\) upper points. So \(d=1_{k+1}\) or \(d=e_ke_{k-1}\cdots e_1\), and \(u\) and \(v\) span the space in (a). By (F3) \(p_k\ot1\) and \(1\ot p_k\) contain \(p_{k-1}\) and, if \(k\le h-3\), also \(p_{k+1}\) with the multiplicity \(1\) and nothing else. This gives the dimensions. The determinant \(A^{2k}-A^{-2k}\) is not \(0\), because \(A^{4k}=e^{\pm2\pi ik/h}\ne1\). Finally \(c_{1,k}(1\ot p_k)\ne0\), since \(c_{1,k}\) is unitary.

(b) The first formula follows from \eqref{e:hexagon} and \eqref{e:natural}, because the left side is \(c_{2,k}(\cu\ot1_k)p_k\). By (a) \(c^-_{1,k}(1\ot p_k)=A^{2k}c_{1,k}(1\ot p_k)+(A^{-k}-A^{3k})u\). So the second formula follows from
\begin{equation}\label{e:cu}
(c_{1,k}\ot1)(1\ot u)(\cu\ot1_k)p_k=-A^{-k-2}\,b .
\end{equation}
In this product the element \(1\ot p_k\ot1\) from \(1\ot u\) can be moved to the left side by \eqref{e:natural}, and it becomes \(p_k\ot1_2\); the other factor of \(1\ot u\) is absorbed by \(p_k\). So the left side of \eqref{e:cu} is \((p_k\ot1_2)(c_{1,k}\ot1)(\cu\ot1_k)p_k\). By \eqref{e:hexagon} \(c_{1,k}=(1\ot c_{1,k-1})(g\ot1_{k-1})\), and by \eqref{e:twist} we get
\[
-A^{-3}(p_k\ot1_2)(1\ot c_{1,k-1}\ot1)(\cu\ot1_k)p_k .
\]
Here \(1\ot c_{1,k-1}\ot1=(A+A^{-1}e_k)\cdots(A+A^{-1}e_2)\). As in (a) only the product of all \(e_i\) contributes: if \(e_2\) is missing, then the arc \(\cu\) joins the first two upper points, and if \(e_2,\dots,e_i\) occur and \(e_{i+1}\) is missing, \(i<k\), then the points \(i\) and \(i+1\) are joined; in both cases the product with \(p_k\ot1_2\) is \(0\). Since \(e_k\cdots e_2(\cu\ot1_k)=1_{k-1}\ot\cu\ot1\), this proves \eqref{e:cu}. The elements \(a\) and \(b\) span \((p_k\ot1_2)\TLJ(k,k+2)p_k\), and by (F3) this space has the dimension \(2\) if \(k\le h-3\).

(c) As in (b), \(c_{1,k}=(1_{k-1}\ot g)(c_{1,k-1}\ot1)\) and \eqref{e:twist} give the element \(-A^{-3}p_k(1_k\ot\ca)(1\ot c_{1,k-1}\ot1)(\cu\ot1_k)p_k\), and in the expansion of \(c_{1,k-1}\) only the product of all \(e_i\) contributes. It gives \(A^{-(k-1)}(1_k\ot\ca)(1_{k-1}\ot\cu\ot1)=A^{-(k-1)}1_k\).

(d) This formula is known, see for instance \cite[Lemma~6.6]{KiO02}. Let \(\Delta_n\in\TL(n,n)\) be the half twist of \(n\) strands: \(\Delta_1=1\) and \(\Delta_{m+n}=(\Delta_n\ot\Delta_m)c_{m,n}\). It is a product of \(n(n-1)/2\) elements \(g_i\), and \(g_ip_n=Ap_n\). So \(\Delta_np_n=p_n\Delta_n=A^{n(n-1)/2}p_n\). If one pulls \(\Delta_n\) through a planar diagram, then the diagram is reflected at a vertical line, and by \eqref{e:twist} every arc between two upper points gives the factor \(-A^{-3}\). Now let \(l=2r\) and \(i=j-r\). A diagram \(d\) with \((p_j\ot p_j)dp_l\ne0\) has only arcs from the first \(j\) to the last \(j\) upper points besides the strands that go through. So \(s\) is a multiple of \((p_j\ot p_j)(1_r\ot\cun i\ot1_r)p_l\), and we may suppose that it is equal to this element. From
\[
\Delta_{2j}(1_r\ot\cun i\ot1_r)=(-A^{-3})^i(1_r\ot\cun i\ot1_r)\Delta_{2r}
\]
and \((p_j\ot p_j)\Delta_{2j}=A^{j(j-1)}(p_j\ot p_j)c_{j,j}\) we get \(A^{j(j-1)}c_{j,j}s=(-1)^iA^{-3i+r(2r-1)}s\), and \(-3(j-r)+2r^2-r-j^2+j=2r(r+1)-j(j+2)\).
\end{proof}

\section{The standard invariant below the index 4}\label{sec:invariant}

\subsection{The system \texorpdfstring{\(\cP\)}{P}}

Let \(N\subseteq M\) be factors of type \(\mathrm{II}_1\) with \([M:N]=\delta^2<4\). By \cite{Jon83} there is an \(h\) with \(\delta=2\cos(\pi/h)\), and \(N'\cap M=\CC\). For \(n\ge0\) we consider the relative tensor products \(X_+^{(n)}\) and \(X_-^{(n)}\) with \(n\) factors \(L^2(M)\), taken alternately over \(M\) and \(N\):
\[
\begin{aligned}
X_+^{(0)}&=L^2(N),& X_+^{(1)}&={}_NL^2(M)_M,& X_+^{(2)}&={}_NL^2(M)\ot_ML^2(M)_N,\ \dots\\
X_-^{(0)}&=L^2(M),& X_-^{(1)}&={}_ML^2(M)_N,& X_-^{(2)}&={}_ML^2(M)\ot_NL^2(M)_M,\ \dots
\end{aligned}
\]
For \(\eps\in\{+,-\}\) and \(m\equiv n\) modulo \(2\) let \(\cP_\eps(m,n)\) be the finite-dimensional space of the bounded maps of bimodules from \(X_\eps^{(m)}\) to \(X_\eps^{(n)}\). We have the product \(xy\), the adjoint \(x^*\), and the tensor product \(x\ot y\in\cP_\eps(m+m',n+n')\) for \(x\in\cP_\eps(m,n)\) and \(y\in\cP_{\eps'}(m',n')\), where \(\eps'=\eps\) if \(m\) is even and \(\eps'=-\eps\) if \(m\) is odd. This system \(\cP\) is one form of the standard invariant; see \cite{Bis97}, \cite{Jon21}. Since \(N'\cap M=\CC\), the inclusion is extremal, and there are \(R_\eps\in\cP_\eps(0,2)\) with \(R_\eps^*R_\eps=\delta\) and \((R_\eps^*\ot1)(1\ot R_{-\eps})=1\). So there is exactly one way to assign to every \(t\in\TL(m,n)\) an element of \(\cP_\eps(m,n)\), for both \(\eps\), such that products, adjoints and tensor products are preserved and \(\cu\) goes to \(R_\eps\). We denote this element by \(t\), too. For \(x\in\cP_\eps(n,n)\) let \(\Tr(x)=\can n(x\ot1_n)\cun n\in\cP_\eps(0,0)=\CC\). This is a faithful positive trace, and \(\Tr(xy)=\Tr(yx)\) for \(x\in\cP_\eps(m,n)\) and \(y\in\cP_\eps(n,m)\). Since \(\Tr(p_{h-1})=0\), the element \(p_{h-1}\) goes to \(0\), and so we have elements of \(\cP_\eps(m,n)\) for all \(t\in\TLJ(m,n)\).

A \emph{subsystem} \(\cQ\) of \(\cP\) consists of subspaces \(\cQ_\eps(m,n)\subseteq\cP_\eps(m,n)\) that contain the elements of \(\TLJ\) and are stable under products, adjoints and tensor products. What follows is true for all subsystems.

For \(S\in\cP_\eps(0,n)\) with even \(n\) let
\begin{equation}\label{e:rotation}
\rho(S)=(1_n\ot\ca)(1\ot S\ot1)\cu\in\cP_{-\eps}(0,n).
\end{equation}
This is the rotation: the last leg of \(S\) is moved to the first place. It is bijective, and \(\rho^n(S)=S\); see \cite{Jon21}. Indeed \(\rho^n(S)=(1_n\ot\can n)(1_n\ot S\ot1_n)\cun n\), and so \(y\rho^n(S)=\can n(Sy\ot1_n)\cun n=\Tr(Sy)=yS\) for all \(y\in\cP_\eps(n,0)\). For even \(l\) let
\[
H_l^\eps=\{S\in\cQ_\eps(0,l):\ca_iS=0\text{ for }1\le i<l\}=p_l\cQ_\eps(0,l),
\]
with \(p_l=0\) for \(l\ge h-1\). So \(H_0^\eps=\CC\) and \(H_l^\eps=0\) for \(l>h-2\).

\begin{lemma}\label{l:structure}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every \(x\in\cQ_\eps(m,n)\) is a finite sum of elements \(t(S\ot1_m)\) with \(S\in H_l^\eps\) and \(t\in\TLJ(l+m,n)\), and also a finite sum of elements \(t(1_m\ot S')\) with \(S'\in H_l^{\eps'}\), where \(\eps'=\eps\) for even \(m\) and \(\eps'=-\eps\) for odd \(m\).
\item If \(0\ne S\in H_l^\eps\), \(t\in\TLJ(l,n)p_l\) and \(tS=0\), then \(t=0\).
\item For \(a\le h-2\) the dimension of \(p_a\cQ_\eps(a,a)p_a\) is the sum of the numbers \(\dim H_l^\eps\) over all even \(l\) with \(0\le l\le\min(2a,\,2(h-2)-2a)\).
\end{enumerate}
\end{lemma}

\begin{proof}
For \(y\in\cQ_\eps(0,n)\) we have \(y=1_ny=\sum_it_i(p_{l_i}t_i^*y)\) by (F2), and \(p_{l_i}t_i^*y\in H_{l_i}^\eps\). The map \(x\mapsto y=(x\ot1_m)\cun m\) is a bijection of \(\cQ_\eps(m,n)\) onto \(\cQ_\eps(0,n+m)\) with the inverse \(y\mapsto(1_n\ot\can m)(y\ot1_m)\). This gives the first statement of (a), and the second one follows in the same way with \((1_m\ot x)\cun m\). In (b) \(t^*t=cp_l\) by (F1), and \(0=S^*t^*tS=cS^*S\). So \(c=0\) and \(t=0\). For (c) we use the same bijection and get
\[
p_a\cQ_\eps(a,a)p_a\cong(p_a\ot p_a)\cQ_\eps(0,2a)=\bigoplus_l(p_a\ot p_a)\TLJ(l,2a)p_lH_l^\eps .
\]
The sum is direct because \(p_l\TLJ(l',l)p_{l'}=0\) for \(l\ne l'\), and (F3) and (b) give the dimensions.
\end{proof}

\subsection{The principal graph}

The vertices of the graph \(\Gamma_\eps\) of \(\cQ\) are the equivalence classes of the minimal projections in the algebras \(\cQ_\eps(n,n)\), \(n\ge0\), where \(q\in\cQ_\eps(m,m)\) and \(q'\in\cQ_\eps(n,n)\) are equivalent if there is an \(x\in\cQ_\eps(m,n)\) with \(x^*x=q\) and \(xx^*=q'\). Two vertices are joined by \(r\) edges if \(q\ot1\) contains \(q'\) with the multiplicity \(r\). Let \(*\) be the vertex of \(1_0\). For \(\cQ=\cP\) the graph \(\Gamma_+\) is the principal graph of \(N\subseteq M\). For a vertex \(v\) of \(q\) let \(d(v)=\Tr(q)\). Then \(d(*)=1\), \(\delta d(v)\) is the sum of the \(d(w)\) over the neighbours \(w\) of \(v\), and \(d(v)\ge1\), because \(\Tr(q)\) is the dimension of a bimodule. So \(\Gamma_\eps\) is a connected graph with a positive eigenvector for the eigenvalue \(\delta<2\). By \cite[Section~1.4]{GHJ89} it is one of the graphs \(A_n\), \(D_n\) with \(n\ge4\), \(E_6\), \(E_7\), \(E_8\), and its Coxeter number is \(h\).

\begin{lemma}\label{l:graph}
Let \(\cQ\) be a subsystem of \(\cP\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(H_l^\eps=0\) for all \(l>0\), then \(\Gamma_\eps=A_{h-1}\).
\item Otherwise let \(k\) be the smallest number \(l>0\) with \(H_l^\eps\ne0\). Then \(\Gamma_\eps\) is one of the graphs \(D_n\), \(E_6\), \(E_7\), \(E_8\), and
\begin{equation}\label{e:hk}
(h,k)=(2n-2,\,2n-4),\quad(12,6),\quad(18,8),\quad(30,10)
\end{equation}
for these graphs. The vertex \(*\) is the end of an arm of maximal length, \(\dim H_k^\eps=1\), \(H_{k+2}^\eps=0\), and \(p_{k/2}\) is the sum of two minimal projections of \(\cQ_\eps(k/2,k/2)\) that are not equivalent.
\item The graphs \(\Gamma_+\) and \(\Gamma_-\) are equal. In the case of \textup{(b)} \(\rho(H_k^\eps)=H_k^{-\eps}\).
\end{enumerate}
\end{lemma}

\begin{proof}
For \(1\le a\le h-2\) the projection \(p_a\ot1\) is the sum of \(p_{a+1}\) and a projection that is equivalent to \(p_{a-1}\), with \(p_{h-1}=0\). By Lemma~\ref{l:structure} (c) \(p_a\) is minimal if and only if \(H_l^\eps=0\) for \(0<l\le\min(2a,2(h-2)-2a)\). Under the hypothesis of (a) all \(p_a\) with \(a\le h-2\) are minimal, and \(\Gamma_\eps\) is the graph with the vertices \(p_0,\dots,p_{h-2}\), each of them joined with the next one.

(b) \(p_a\) is minimal for \(a<k/2\), and \(p_{k/2}\cQ_\eps(k/2,k/2)p_{k/2}\) has the dimension \(1+\dim H_k^\eps\), because \(k\le h-2\). So \(p_{k/2}\) is not minimal. If \(k=2\), then \(p_1=1_1\) is the sum of at least two projections with \(\Tr\ge1\), and \(\delta\ge2\), a contradiction. So \(k\ge4\), and \(p_0,\dots,p_{k/2-1}\) are vertices, each joined with the next one, and the other neighbours of \(p_{k/2-1}\) are the minimal parts of \(p_{k/2}\). In \(\Gamma_\eps\) there are no multiple edges and no vertices with more than three neighbours. So \(p_{k/2}\) has exactly two minimal parts, they are not equivalent, and \(\dim H_k^\eps=1\). The vertex \(p_{k/2-1}\) is the one with three neighbours, and \(*\) is the end of an arm with \(k/2-1\) edges. On an arm of length \(r\) the values of \(d\) are proportional to \([1],[2],\dots,[r+1]\), counted from the end. So the value at the end is the value at the vertex with three neighbours divided by \([r+1]\). In all graphs \(D_n\) and \(E_n\) we have \(r+1\le h/2\), and for these \(r\) the number \([r+1]\) increases with \(r\). Since \(d(*)=1\) is the smallest value of \(d\), the arm of \(*\) has the maximal length. The lengths of the arms are \(n-3,1,1\) for \(D_n\) and \(2,2,1\), \(3,2,1\) and \(4,2,1\) for \(E_6\), \(E_7\) and \(E_8\), and the Coxeter numbers are \(2n-2\), \(12\), \(18\), \(30\). This gives \eqref{e:hk}.

For \(D_n\) we have \(k+2=h\) and \(H_{k+2}^\eps=0\). For \(E_n\) the two parts of \(p_{k/2}\) lie on arms of the lengths \(2\) and \(1\). So the first one has only one neighbour \(w\) besides \(p_{k/2-1}\), and the second one has none, and \(p_{k/2}\ot1\) is equivalent to \(p_{k/2-1}\oplus p_{k/2-1}\oplus w\). Hence \(p_{k/2+1}\) is equivalent to \(p_{k/2-1}\oplus w\), and \(p_{k/2+1}\cQ_\eps(k/2+1,k/2+1)p_{k/2+1}\) has the dimension \(2\). By Lemma~\ref{l:structure} (c) and since \(k\le h-4\), this dimension is \(1+\dim H_k^\eps+\dim H_{k+2}^\eps\). So \(H_{k+2}^\eps=0\).

(c) Let \(k>0\) be the smallest number for which \(H_k^+\) or \(H_k^-\) is not \(0\), if there is one, and let \(H_k^\eps\ne0\). Then \(k\ge4\) by (b). Let \(S\in H_k^\eps\). We have \(\ca_i\rho(S)=0\) for \(2\le i<k\). The element \(S'=\ca_1\rho(S)\) of \(\cQ_{-\eps}(0,k-2)\) belongs to \(\TLJ(0,k-2)\) by Lemma~\ref{l:structure} (a) and the choice of \(k\), and it satisfies \(\ca_iS'=0\) for all \(i\). So \(S'=p_{k-2}S'=0\), and \(\rho(S)\in H_k^{-\eps}\). Hence \(H_k^{-\eps}\ne0\), and \(\rho\) maps \(H_k^\eps\) onto \(H_k^{-\eps}\), because both have the dimension \(1\). By (a) and \eqref{e:hk} the graphs are determined by \(h\) and \(k\).
\end{proof}

\section{A strand passes over \texorpdfstring{\(S\)}{S}}\label{sec:transparency}

Now let \(\Gamma_+=\Gamma_-\) be \(D_n\) or \(E_n\), let \(k\) be as in Lemma~\ref{l:graph}, and let \(S_+\in H_k^+\) and \(S_-\in H_k^-\) be unit vectors, that is, \(S_\eps^*S_\eps=1\). Since \(k\) is even, \(c_{1,k}\) and \(c^-_{1,k}\) depend only on \(A^2\). Figure~\ref{f:pass} shows the formula that we are going to prove.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line width=.7pt,scale=.8]
\begin{scope}
\draw (0,0) rectangle (1.8,-.6); \node at (.9,-.3) {\(S_+\)};
\foreach \x in {.3,.7,1.1,1.5} \draw (\x,0)--(\x,1.4);
\draw (2.3,-1)--(2.3,1.4);
\node at (3.1,.2) {\(=\)};
\end{scope}
\begin{scope}[xshift=4cm]
\draw (.9,0) rectangle (2.7,-.6); \node at (1.8,-.3) {\(S_-\)};
\foreach \x in {1.2,1.6,2,2.4} \draw (\x,0) .. controls (\x,.6) and (\x-.7,.8) .. (\x-.7,1.4);
\draw[white,line width=5pt] (.4,0) .. controls (.4,.6) and (2.8,.7) .. (2.8,1.4);
\draw (.4,-1)--(.4,0) .. controls (.4,.6) and (2.8,.7) .. (2.8,1.4);
\end{scope}
\end{tikzpicture}
\caption{The formula \(S_+\ot1=c_{1,k}(1\ot S_-)\)}\label{f:pass}
\end{figure}

\begin{proposition}\label{p:transparent}
One of the two numbers \(A^2\) in \eqref{e:A} has the following property: if \(S_-\) is multiplied by a suitable number of absolute value \(1\), then
\begin{equation}\label{e:pass}
S_+\ot1=c_{1,k}(1\ot S_-),\qquad S_-\ot1=c_{1,k}(1\ot S_+).
\end{equation}
If the graph is \(D_n\), then both numbers \(A^2\) have this property. If the graph is \(E_n\), then only one of them has it.
\end{proposition}

\begin{proof}
By Lemma~\ref{l:structure} (a) \(S_+\ot1\in\cQ_+(1,k+1)\) is a sum of elements \(t(1\ot S')\) with \(S'\in H_l^-\) and \(t\in(p_k\ot1)\TLJ(l+1,k+1)(1\ot p_l)\). By (F3) such a \(t\) is \(0\) if \(l\) is different from \(k-2\), \(k\) and \(k+2\). We have \(H_{k-2}^-=0\), because \(0<k-2<k\), and \(H_{k+2}^-=0\) by Lemma~\ref{l:graph}. So there are elements \(t\) and, for the same reason, \(t'\) of \((p_k\ot1)\TLJ(k+1,k+1)(1\ot p_k)\) with
\[
S_+\ot1=t(1\ot S_-),\qquad S_-\ot1=t'(1\ot S_+).
\]
We put a strand that turns back on the left side of \(S_+\) and move it to the right. By the two formulas
\[
\begin{aligned}
(1_k\ot\cu)S_+=(S_+\ot1_2)\cu&=(t\ot1)(1\ot S_-\ot1)\cu\\
&=(t\ot1)(1\ot t')(1_2\ot S_+)\cu=(t\ot1)(1\ot t')(\cu\ot1_k)S_+ .
\end{aligned}
\]
By Lemma~\ref{l:structure} (b) we can omit \(S_+\):
\begin{equation}\label{e:naturality}
a=(1_k\ot\cu)p_k=(t\ot1)(1\ot t')(\cu\ot1_k)p_k .
\end{equation}

Let \(k\le h-3\). By Lemma~\ref{l:crossings} (a) \(t=(xc_{1,k}+yc^-_{1,k})(1\ot p_k)\) and \(t'=(x'c_{1,k}+y'c^-_{1,k})(1\ot p_k)\) with complex numbers. We insert this into \eqref{e:naturality} and use Lemma~\ref{l:crossings} (b), also with \(A^{-1}\) in the place of \(A\). The terms with \(xx'\) and \(yy'\) are multiples of \(a\). The coefficient of \(b\) is
\[
\bigl(A^{-2}xy'-A^2yx'\bigr)(A^{2k}-A^{-2k}).
\]
So \(xy'=A^4x'y\). If we exchange the roles of \(S_+\) and \(S_-\), we get \(x'y=A^4xy'\), and hence \(xy'=A^8xy'\). Here \(A^8=e^{\pm4\pi i/h}\ne1\), because \(h\ge3\). So \(xy'=x'y=0\). Since \(t\ne0\) and \(t'\ne0\), either \(y=y'=0\) or \(x=x'=0\). In the second case we replace \(A\) by \(A^{-1}\) and are in the first case. Now \(S_+\ot1=xc_{1,k}(1\ot S_-)\) and \(S_-\ot1=x'c_{1,k}(1\ot S_+)\), and \eqref{e:naturality} gives \(xx'=1\). We have \(|x|=1\), because \(S_\eps\ot1\) and \(1\ot S_\eps\) are isometries and \(c_{1,k}\) is unitary. If we replace \(S_-\) by \(xS_-\), then we get \eqref{e:pass}. Both numbers \(A^2\) cannot have the property. For otherwise \(c_{1,k}(1\ot S_-)=\omega c^-_{1,k}(1\ot S_-)\) with a number \(\omega\). The element \(t''=(c_{1,k}-\omega c^-_{1,k})(1\ot p_k)\) satisfies \(t''(1\ot S_-)=0\), so \((1\ot t'')(\cu\ot1_k)S_-=0\), and by Lemma~\ref{l:structure} (b) \((1\ot t'')(\cu\ot1_k)p_k=0\) and \(t''=0\). This contradicts Lemma~\ref{l:crossings} (a).

If \(k=h-2\), then \(t=xc_{1,k}(1\ot p_k)\) and \(t'=x'c_{1,k}(1\ot p_k)\) for both numbers \(A^2\) by Lemma~\ref{l:crossings} (a), and we finish as before. By \eqref{e:hk} \(k=h-2\) for \(D_n\), and \(k\le h-3\) for \(E_n\).
\end{proof}

From \eqref{e:pass} and \eqref{e:hexagon} we get for all \(m\), with \(\eps'=\eps\) for even \(m\) and \(\eps'=-\eps\) for odd \(m\),
\begin{equation}\label{e:passm}
S_\eps\ot1_m=c_{m,k}(1_m\ot S_{\eps'}).
\end{equation}

\section{The graphs \texorpdfstring{\(D_{2n+1}\) and \(E_7\)}{D(2n+1) and E7}}\label{sec:rotation}

\begin{proposition}\label{p:rotation}
\(\rho(S_\eps)=-A^{-k-2}S_{-\eps}\), and \(k(k+2)/4h\) is an integer. So the graphs \(D_n\) with odd \(n\) and \(E_7\) do not occur.
\end{proposition}

\begin{proof}
By \eqref{e:rotation} and \eqref{e:pass}
\[
\rho(S_\eps)=(1_k\ot\ca)(1\ot S_\eps\ot1)\cu=(1_k\ot\ca)(1\ot c_{1,k})(1_2\ot S_{-\eps})\cu=(1_k\ot\ca)(1\ot c_{1,k})(\cu\ot1_k)S_{-\eps}.
\]
Since \(\rho(S_\eps)=p_k\rho(S_\eps)\) by Lemma~\ref{l:graph} (c), Lemma~\ref{l:crossings} (c) gives the first statement. Now \(\rho^k(S_\eps)=S_\eps\), and \(k\) is even. So \(A^{k(k+2)}=1\). The number \(k(k+2)\) is divisible by \(8\), and by \eqref{e:A}
\[
A^{k(k+2)}=(-1)^{k(k+2)/2}e^{\pm i\pi k(k+2)/2h}=e^{\pm2\pi i\,k(k+2)/4h}.
\]
By \eqref{e:hk} \(k(k+2)/4h\) is \((n-2)/2\) for \(D_n\), \(1\) for \(E_6\), \(10/9\) for \(E_7\) and \(1\) for \(E_8\).
\end{proof}

\section{Uniqueness}\label{sec:uniqueness}

\begin{proposition}\label{p:uniqueness}
Let two subfactors have the same index less than \(4\) and the same principal graph. If this is \(E_6\) or \(E_8\), let also the number \(A^2\) in Proposition~\ref{p:transparent} be the same. Then the systems \(\cP\) of the two subfactors are isomorphic: there are unitary maps between the spaces \(\cP_\eps(m,n)\), with the scalar product \(\langle x,y\rangle=\Tr(y^*x)\), that preserve products, adjoints and tensor products and carry \(\cu\) to \(\cu\).
\end{proposition}

\begin{proof}
If the graph is \(A_n\), then \(\cP_\eps(m,n)=\TLJ(m,n)\) by Lemma~\ref{l:structure} (a). Let the graph be \(D_n\) or \(E_n\), and let \(m=k/2\).

\emph{A quadratic equation.} Let \(T=(1_m\ot\can m)(S_+\ot1_m)\in p_m\cP_+(m,m)p_m\), so that \(S_+=(T\ot1_m)\cun m\). By Lemma~\ref{l:structure} (c) \(p_m\) and \(T\) form a basis of \(p_m\cP_+(m,m)p_m\), and \(p_m=q_1+q_2\) with minimal projections \(q_1\) and \(q_2\) by Lemma~\ref{l:graph}. We have \(\Tr(T)=\can mS_+=0\), and \(\Tr(T^*T)=S_+^*S_+=1\). So \(T^*\) is a multiple of \(T\), and we can multiply \(S_+\) by a number such that \(T=T^*\). Then \(T=x_1q_1+x_2q_2\) with \(x_1d_1+x_2d_2=0\) and \(x_1^2d_1+x_2^2d_2=1\), where \(d_i=\Tr(q_i)\). The numbers \(d_1\), \(d_2\) are values of the eigenvector \(d\) and are determined by the graph. So \(T\) is determined up to the sign, and \(T^2=\alpha T+\beta p_m\) with real numbers \(\alpha\) and \(\beta\) that are determined up to the sign of \(\alpha\). We choose the sign of \(S_+\) such that \(\alpha\ge0\). By \eqref{e:pass} \(S_-\) is determined by \(S_+\) and \(A^2\). If the graph is \(D_n\), where both numbers \(A^2\) are possible, then we take the same one for the two subfactors.

\emph{All elements.} We have
\begin{equation}\label{e:Sstar}
S_\eps^*=\can k(S_\eps\ot1_k).
\end{equation}
For \(\eps=+\) this follows from \(S_+=(T\ot1_m)\cun m\), \(T=T^*\) and \(\can m(1_m\ot\can m\ot1_m)=\can k\). By \eqref{e:pass} \(1\ot S_-=c_{1,k}^*(S_+\ot1)\), and so \(1\ot S_-^*=(\can k\ot1)(S_+\ot1_{k+1})c_{1,k}=(\can k\ot1)c_{1,2k}(1\ot S_-\ot1_k)=1\ot\can k(S_-\ot1_k)\). Let \(\cQ_\eps(m',n)\) be the span of all \(t(S_\eps^{\ot r}\ot1_{m'})\) with \(r\ge0\) and \(t\in\TLJ(rk+m',n)\), where \(S_\eps^{\ot r}=S_\eps\ot\cdots\ot S_\eps\). Products of such elements have the same form, because \((S_\eps\ot1)t=(1_k\ot t)(S_\eps\ot1)\). The adjoints have it by \eqref{e:Sstar}, and the tensor products by \eqref{e:passm}, because \(1_{m'}\ot S_{\eps'}=c_{m',k}^*(S_\eps\ot1_{m'})\). So \(\cQ\) is a subsystem of \(\cP\). Since \(S_\eps\) belongs to \(\cQ\), the number \(k\) is the same for \(\cQ\) and for \(\cP\), and by Lemma~\ref{l:graph} the graphs of the two systems are equal. The dimension of \(\cQ_\eps(n,n)\) is the number of pairs of paths of length \(n\) on this graph that begin in \(*\) and have the same end. So \(\cQ=\cP\).

\emph{Evaluation of closed diagrams.} We show that the numbers \(y\,S_+^{\ot r}\) with \(y\in\TL(rk,0)\) depend only on \(h\), \(k\), \(\alpha\) and \(\beta\). Let \(y\) be a diagram and \(r\ge1\). The \(rk\) points are divided into \(r\) blocks. If \(y\) joins two points of one block, then it also joins two neighbouring points of a block, since the points between them are joined among themselves, and the number is \(0\). In the other case there is a block that is joined only with its neighbours. This is clear if every arc joins neighbouring blocks. Otherwise let an arc join the blocks \(i\) and \(j\), where \(j-i\ge2\) is as small as possible. The arcs that begin in the block \(i+1\) stay below this arc and so end in the blocks \(i,\dots,j\), and by the choice of the arc they end in the blocks \(i\) and \(i+2\). A block that is joined only with its neighbours is joined with one of them by at least \(m=k/2\) arcs. So there are two neighbouring blocks for which the last \(m\) points of the first one and the first \(m\) points of the second one are joined by \(\can m\). Now
\[
(1_m\ot\can m\ot1_m)(S_+\ot S_+)=(T^2\ot1_m)\cun m=\alpha S_++\beta(p_m\ot1_m)\cun m .
\]
So \(yS_+^{\ot r}\) is a combination of numbers of the same kind with \(r-1\) and \(r-2\) factors \(S_+\), and the statement follows by induction. The same is true for \(S_-\) with \(A\) as a further datum: if \(y\in\TL(rk,0)\), then \(\delta\,yS_-^{\ot r}=\ca(1\ot yS_-^{\ot r}\ot1)\cu\), and by \eqref{e:passm} this is \(y'S_+^{\ot r}\) with an element \(y'\in\TL(rk,0)\) that is determined by \(y\) and \(A\).

\emph{End of the proof.} The scalar product of \(tS_\eps^{\ot r}\) and \(t'S_\eps^{\ot r'}\) in \(\cP_\eps(0,n)\) is \((t'S_\eps^{\ot r'})^*tS_\eps^{\ot r}\). By \eqref{e:Sstar} it has the form \(yS_\eps^{\ot(r+r')}\) with an element \(y\) that depends only on \(t\) and \(t'\). So it is the same for both subfactors, and \(tS_\eps^{\ot r}\mapsto tS_\eps^{\ot r}\) defines unitary maps between the spaces \(\cP_\eps(0,n)\) of the two subfactors. In the same way we get maps for all \(\cP_\eps(m',n)\cong\cP_\eps(0,n+m')\). They preserve products, adjoints and tensor products, because the formulas for these operations are the same.
\end{proof}

\section{Existence}\label{sec:existence}

\subsection{Paths}

Let \(G\) be one of the graphs \(A_{h-1}\), \(D_{2n}\), \(E_6\), \(E_8\) with the Coxeter number \(h\), and let \(*\) be the end of an arm of maximal length, for \(A_{h-1}\) one of the two ends. Let \(d\) be the positive function on the vertices with \(d(*)=1\) for which \(\delta d(v)\) is the sum of the values at the neighbours of \(v\). A path \(\xi=(v_0,\dots,v_m)\) of length \(m\) is a sequence of vertices such that \(v_{i-1}\) and \(v_i\) are neighbours. Paths \(\xi\) and \(\eta\) can be put together to a path \(\xi\ot\eta\) if \(\eta\) begins where \(\xi\) ends. Let \(V_m\) be the Hilbert space with the orthonormal basis of all paths of length \(m\) that begin in \(*\). For vertices \(v\) let
\[
\cu_v=\sum_w\Bigl(\frac{d(w)}{d(v)}\Bigr)^{1/2}(v,w,v),
\]
where \(w\) runs through the neighbours of \(v\). We let \(\cu\) act by \(\xi\ot\eta\mapsto\xi\ot\cu_v\ot\eta\), where \(v\) is the end of \(\xi\), and \(\ca\) by the adjoint operator. The equations \(\ca\cu=\delta\) and \((\ca\ot1)(1\ot\cu)=1\) are easy to check. So every \(t\in\TL(m,n)\) defines an operator \(V_m\to V_n\), and more generally an operator on the paths with given beginning and end. All these operators preserve the beginning and the end of a path.

Let \(\cE_m\) be the algebra of all operators on \(V_m\) that preserve the ends of the paths. These are the string algebras of Ocneanu \cite{Ocn88}. We regard \(\cE_m\) as a subalgebra of \(\cE_{m+1}\), where \(x\in\cE_m\) acts on the first \(m\) steps. The formula
\[
\tau(x)=\delta^{-m}\sum_vd(v)\Tr\bigl(x|_{V_m(v)}\bigr)
\]
defines a trace on the union of the \(\cE_m\), where \(V_m(v)\) is spanned by the paths with the end \(v\). Let \(M\) be the von Neumann algebra that is generated by this union in the representation that belongs to \(\tau\). Since \(G\) is connected, the theorem of Perron and Frobenius shows that \(\tau\) is the only tracial state on the union. So \(M\) is a factor, and it is the hyperfinite factor of type \(\mathrm{II}_1\), except for \(G=A_2\), where all \(\cE_m\) are equal to \(\CC\); see \cite{GHJ89}. In the following \(G\ne A_2\). As for the trace \(\Tr\) in Section~\ref{sec:invariant}, one sees that \(\tau(p_{h-1})=0\), so that \(p_{h-1}\) acts as \(0\). We have \(e_i\in\cE_m\) for \(1\le i<m\), and \(e_i\) commutes with \(\cE_m\) for \(i>m\).

\begin{lemma}\label{l:paths}
Let \(\Phi_m\) be the conditional expectation of \(M\) onto \(\cE_m\) that preserves \(\tau\). Then \(\Phi_m(e_m)=\delta^{-1}\), and \(\Phi_m(x)\ge\delta^{-2}x\) for all \(x\ge0\) in \(\cE_{m+1}\).
\end{lemma}

\begin{proof}
Let \(x\) be the projection onto the multiples of a unit vector \(\zeta=\sum_v\zeta_v\ot(v,w)\in V_{m+1}(w)\) with \(\zeta_v\in V_m(v)\). For \(y\in\cE_m\) we have \(\tau(xy)=\delta^{-m-1}d(w)\sum_v\langle y\zeta_v,\zeta_v\rangle\). So \(\Phi_m(x)=\sum_v\frac{d(w)}{\delta d(v)}\,\zeta_v\zeta_v^*\), where \(\zeta_v\zeta_v^*\) is the operator \(\xi\mapsto\langle\xi,\zeta_v\rangle\zeta_v\). The numbers \(a_v=d(v)/(\delta d(w))\) for the neighbours \(v\) of \(w\) have the sum \(1\), and by the Cauchy--Schwarz inequality
\[
|\langle\xi,\zeta\rangle|^2\le\sum_va_v^{-1}|\langle\xi,\zeta_v\ot(v,w)\rangle|^2\qquad(\xi\in V_{m+1}(w)).
\]
The right side is \(\delta^2\langle \Phi_m(x)\xi,\xi\rangle\). So \(x\le\delta^2\Phi_m(x)\) for these projections \(x\), and hence for all \(x\ge0\) in \(\cE_{m+1}\). For the first statement let \(y\in\cE_m\). If \(\zeta\) is a path of length \(m-1\) from \(*\) to \(w\) and \(v\) is a neighbour of \(w\), then the diagonal coefficient of \(e_my\) at the path \(\zeta\ot(w,v,w)\) is \(\frac{d(v)}{d(w)}\langle y\zeta',\zeta'\rangle\) with \(\zeta'=\zeta\ot(w,v)\), and at all other paths it is \(0\). We multiply with \(\delta^{-m-1}d(w)\), take the sum and get \(\tau(e_my)=\delta^{-1}\tau(y)\).
\end{proof}

\subsection{The generator}

A vector \(\xi\in V_l(*)\) is called \emph{uncappable} if \(\ca_i\xi=0\) for \(1\le i<l\). Ocneanu calls such vectors essential paths, and the recursion below is his moderated Pascal rule; see \cite[Section~5]{Ocn00} and \cite[Section~2.1 of the version of 1999]{Got10}. Let \(m_l\) be the number of linearly independent uncappable vectors in \(V_l(*)\). It is \(0\) for \(l\ge h-1\), because \(p_{h-1}\) acts as \(0\). For \(l\le h-2\) the space \(p_lV_l(v)\) has the dimension \((v_l)_v\), where \(v_0\) is the characteristic function of \(*\), \(v_1=\Lambda v_0\) and \(v_{l+1}=\Lambda v_l-v_{l-1}\) for the adjacency matrix \(\Lambda\) of \(G\); this follows from \(p_l\ot1\cong p_{l+1}\oplus p_{l-1}\). So \(m_l=(v_l)_*\) for these \(l\). If \(G=A_{h-1}\), then \(m_l=0\) for \(l>0\), and \(\cE_m\) is generated by \(e_1,\dots,e_{m-1}\); the second statement is contained in the proof of Lemma~\ref{l:generators}. Now let \(G\) be \(D_{2n}\), \(E_6\) or \(E_8\), let \(k\) be the number in \eqref{e:hk}, and \(m=k/2\). One finds
\begin{equation}\label{e:exponents}
\{l:m_l\ne0\}=\{0,k\},\qquad\{0,6\},\qquad\{0,10,18,28\}
\end{equation}
for \(D_{2n}\), \(E_6\) and \(E_8\), and all these \(m_l\) are \(1\). So there is an uncappable unit vector \(S\in V_k(*)\). It is unique up to a factor, and we can choose it with real coefficients. Let \(T\in\cE_m\) be the operator \(\xi\mapsto(1_m\ot\can m)(S\ot\xi)\) on \(V_m\).

\begin{lemma}\label{l:generators}
\(T\) is self-adjoint, \(e_iT=Te_i=0\) for \(1\le i<m\), \(T\) is not a multiple of \(p_m\), and the algebra \(\cE_j\) is generated by \(e_1,\dots,e_{j-1}\) if \(j<m\), and by \(e_1,\dots,e_{j-1}\) and \(T\) if \(j\ge m\).
\end{lemma}

\begin{proof}
There are exactly two vertices \(w_1\), \(w_2\) at the distance \(m\) from \(*\), both joined with the vertex \(w_0\) with three neighbours, and only one path from \(*\) to each of them. So \(p_m\) is the projection onto the two paths \(\xi_1\), \(\xi_2\) of length \(m\) from \(*\) to \(w_1\) and \(w_2\), because all other paths of length \(m\) end at a smaller distance and \(p_mV_m(v)\) has the dimension \((v_m)_v\), which is \(0\) for them and \(1\) for \(w_1\), \(w_2\). By the definition \(e_iT=Te_i=0\). So \(T\) is a multiple \(x_1\) of \(1\) on \(\CC\xi_1\) and \(x_2\) on \(\CC\xi_2\), and it is \(0\) on the other paths. The numbers \(x_1\) and \(x_2\) are real. If \(T\) were a multiple of \(p_m\), then \(S=(T\ot1_m)\cun m\) would be a multiple of \((p_m\ot1_m)\cun m\), and this is not uncappable, because \(\can m(p_m\ot1_m)\cun m=[m+1]\ne0\).

We show by induction that \(\cE_{j+1}\) is generated by \(\cE_j\) and \(e_j\), with \(T\) as a further generator if \(j+1=m\). For a vertex \(w\) with \(V_{j-1}(w)\ne0\) the vectors \(xe_j\zeta\) with \(x\in\cE_j\) and \(\zeta\in V_{j+1}(w)\) span \(V_{j+1}(w)\), because \(\cu\) has positive coefficients. So the operators \(xe_jy\) with \(x,y\in\cE_j\) span an ideal of \(\cE_{j+1}\), the direct sum of the algebras of all operators on \(V_{j+1}(w)\) for these \(w\). Let \(z\) be its unit. The other vertices \(w\) with \(V_{j+1}(w)\ne0\) have the distance \(j+1\) from \(*\). Since \(G\) is a tree, there is only one path of length \(j+1\) from \(*\) to such a \(w\), and it passes through a vertex \(v\) at the distance \(j\). If \(v\ne w_0\), then \(w\) is the only such vertex for \(v\), and the projection onto this path is \(q(1-z)\), where \(q\in\cE_j\) is the projection onto \(V_j(v)\). If \(v=w_0\), then \(j+1=m\), and the two paths are separated by \(T\), because \(x_1\ne x_2\).
\end{proof}

\subsection{The endomorphism}

Let \(A\) be one of the numbers in \eqref{e:A}. For \(x\in\cE_m\) let
\[
\sigma(x)=c_{1,m}^*(x\ot1)c_{1,m}\in\cE_{m+1}.
\]
Here \(x\ot1\) is \(x\) as an element of \(\cE_{m+1}\). This does not depend on \(m\): by \eqref{e:hexagon} \(c_{1,m+1}=(1_m\ot g)(c_{1,m}\ot1)\), and \(1_m\ot g=g_{m+1}\) commutes with \(x\in\cE_m\). So \(\sigma\) is an injective homomorphism of the union of the \(\cE_m\) into itself that preserves \(\tau\), and it extends to an endomorphism \(\sigma\) of \(M\). On the paths the crossing \(g\) is the connection that Ocneanu gives for each of these graphs, see \cite[p.~159]{Ocn88}, \cite[proof of Theorem~3.1]{Kaw95} and, with the picture of the crossing, \cite[Corollary~4.4 in the version of 1999]{Got10}. Lemma~\ref{l:commute} below says that it is flat. By \eqref{e:natural} \(\sigma(e_i)=e_{i+1}\), and by induction with \eqref{e:natural} and \eqref{e:hexagon}
\begin{equation}\label{e:rhopower}
\sigma^j(x)=c_{j,m}^*(x\ot1_j)c_{j,m}\qquad(x\in\cE_m).
\end{equation}

\begin{lemma}\label{l:index}
\([M:\sigma(M)]=\delta^2\), and \(M\supseteq\sigma(M)\supseteq\sigma^2(M)\supseteq\cdots\) is a tunnel, that is, \(\sigma^{j}(M)\subseteq\sigma^{j-1}(M)\) is obtained from \(\sigma^{j-1}(M)\subseteq\sigma^{j-2}(M)\) by the downward basic construction, for \(j\ge2\).
\end{lemma}

\begin{proof}
Let \(E\) be the conditional expectation of \(M\) onto \(\sigma(M)\). For \(x\ge0\) in \(\cE_{m+1}\) the expectation onto \(\sigma(\cE_m)\) is \(c_{1,m}^*\Phi_m(c_{1,m}xc_{1,m}^*)c_{1,m}\ge\delta^{-2}x\) by Lemma~\ref{l:paths}. The union of the algebras \(\sigma(\cE_m)\) is dense in \(\sigma(M)\). So \(E(x)\ge\delta^{-2}x\) for all \(x\ge0\) in \(M\). On the other hand let \(y\in\cE_m\). Then \(\tau(e_1\sigma(y))=\tau(c_{1,m}e_1c_{1,m}^*y)\). With \(c_{1,m}=g_m\cdots g_1\), \(g_1e_1g_1^*=e_1\) and the relations \(g_{i+1}e_ig_{i+1}^*=g_i^*e_{i+1}g_i\) we get
\[
c_{1,m}e_1c_{1,m}^*=w^*e_mw,\qquad w=g_{m-1}g_{m-2}\cdots g_1\in\cE_m .
\]
By Lemma~\ref{l:paths} \(\tau(e_1\sigma(y))=\delta^{-1}\tau(y)\). So \(E(e_1)=\delta^{-1}\), and for the projection \(f=\delta^{-1}e_1\) we have \(E(f)=\delta^{-2}\). By Pimsner and Popa \cite[Theorem~2.2]{PiP86} \([M:\sigma(M)]^{-1}\) is the largest number \(\lambda\) with \(E(x)\ge\lambda x\) for all \(x\ge0\). For \(x=f\) this gives \(\lambda\le\delta^{-2}\). Hence \([M:\sigma(M)]=\delta^2\).

By \cite[Corollary~1.8]{PiP86} \(P=\sigma(M)\cap\{f\}'\) is a factor with \([\sigma(M):P]=\delta^2\), and \(\sigma(M)\subseteq M\) is the basic construction for \(P\subseteq\sigma(M)\). By \eqref{e:rhopower} and \eqref{e:natural} \(\sigma^2(M)\) commutes with \(e_1\), so \(\sigma^2(M)\subseteq P\). Since \([\sigma(M):\sigma^2(M)]=\delta^2\), too, we have \(P=\sigma^2(M)\). The statement for the other \(j\) follows if we apply \(\sigma^{j-2}\).
\end{proof}

\begin{lemma}\label{l:commute}
Let \(G\) be \(D_{2n}\), \(E_6\) or \(E_8\). Then \(T\) and \(e_1,\dots,e_{m-1}\) commute with \(\sigma^m(M)\).
\end{lemma}

\begin{proof}
By \eqref{e:rhopower} and \eqref{e:natural} \(e_i\) commutes with \(\sigma^m(M)\) for \(i<m\). By Lemma~\ref{l:generators} \(M\) is generated by \(T\) and all \(e_i\). So \(\sigma^m(M)\) is generated by \(\sigma^m(T)\) and the \(e_i\) with \(i>m\), which commute with \(T\in\cE_m\). It remains to show that \(T\) commutes with \(\sigma^m(T)\).

\emph{First we show \(c_{k,k}(S\ot S)=S\ot S\).} By (F2) \(p_k\ot p_k\) is a sum of elements \(ss^*\) with \(s\in(p_k\ot p_k)\TLJ(l,2k)p_l\) for the numbers \(l\) in (F3). The vector \(s^*(S\ot S)\) is uncappable, and so it is \(0\) if \(l\) does not belong to the set \eqref{e:exponents}. By (F3) only the following numbers \(l\) remain: \(0\) for \(D_{2n}\), \(0\) and \(6\) for \(E_6\), and \(0\), \(10\) and \(18\) for \(E_8\). For them the number \(\lambda_l=(-1)^{(2k-l)/2}A^{l(l+2)/2-k(k+2)}\) in Lemma~\ref{l:crossings} (d) is \(1\). For \(l=0\) this is \(A^{k(k+2)}=1\), which we have seen in the proof of Proposition~\ref{p:rotation}. For \(E_6\) we have \(A^{24}=(-e^{\pm i\pi/12})^{12}=-1\) and \(\lambda_6=-A^{-24}=1\). For \(E_8\) we have \(A^{60}=(-e^{\pm i\pi/30})^{30}=-1\), \(\lambda_{10}=-A^{-60}=1\) and \(\lambda_{18}=-A^{60}=1\).

\emph{Now we calculate with diagrams.} For a path \(\xi\) from \(*\) let \(L\xi=S\ot\xi\). Then \(Lt=(1_k\ot t)L\) for \(t\in\TL(j,j')\). On \(V_{2m}\) we have \(T=t_1L\) with \(t_1=1_m\ot\can m\ot1_m\), and by \eqref{e:rhopower} \(\sigma^m(T)=t_2L\) with
\[
t_2=c_{m,m}^*(1_m\ot\can m\ot1_m)(1_k\ot c_{m,m})=(1_{k}\ot\can m)(c_{m,k}^*\ot1_m).
\]
The second equation says that \(m\) strands that pass over all others can be pulled over the arcs \(\can m\); it follows from \eqref{e:natural} and \eqref{e:hexagon}. So
\[
T\sigma^m(T)=t_1(1_k\ot t_2)L^2,\qquad\sigma^m(T)T=t_2(1_k\ot t_1)L^2 .
\]
The diagrams \(D_1=t_1(1_k\ot t_2)\) and \(D_2=t_2(1_k\ot t_1)\) in \(\TL(2k+2m,2m)\) have four groups of lower points: the legs of the two vectors \(S\) and two groups of \(m\) points. In both diagrams the first group of \(m\) points is joined with the second half of the legs of the \(S\) that belongs to \(T\), and the second group with the second half of the legs of the other \(S\). In \(D_1\) the \(S\) that belongs to \(T\) stands on the left, in \(D_2\) on the right side. If in \(D_2(c_{k,k}\ot1_{2m})\) all strands that begin in the first \(S\) are pulled over the others, then we get \(D_1\) (Figure~\ref{f:commute}). So \(D_1=D_2(c_{k,k}\ot1_{2m})\), and
\[
T\sigma^m(T)\xi=D_1(S\ot S\ot\xi)=D_2(c_{k,k}(S\ot S)\ot\xi)=D_2(S\ot S\ot\xi)=\sigma^m(T)T\xi
\]
for \(\xi\in V_{2m}\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line width=1pt,scale=.95]
% D_1: a1 a2 b1 b2 X1 X2 ; X1 passes over b1,b2 to a2 ; b2-X2 ; tops a1, b1
\begin{scope}
\foreach \x/\n in {0/a_1,1/a_2,2/b_1,3/b_2,4/x_1,5/x_2} \node[below] at (\x,0) {\(\n\)};
\draw (0,0) .. controls (0,1.2) and (.6,1.6) .. (.6,2.4);
\draw (2,0) .. controls (2,1.2) and (2.4,1.6) .. (2.4,2.4);
\draw (3,0) .. controls (3,1.6) and (5,1.6) .. (5,0);
\draw[white,line width=6pt] (1,0) .. controls (1.2,1.5) and (3.8,1.5) .. (4,0);
\draw (1,0) .. controls (1.2,1.5) and (3.8,1.5) .. (4,0);
\node at (2.5,-.95) {\(D_1\)};
\end{scope}
\node at (6.1,1.1) {\(=\)};
\begin{scope}[xshift=7.2cm]
\foreach \x/\n in {0/a_1,1/a_2,2/b_1,3/b_2,4/x_1,5/x_2} \node[below] at (\x,0) {\(\n\)};
\draw (2,0) .. controls (2,.7) and (0,.6) .. (.0,1.1) .. controls (0,1.6) and (2.4,1.7) .. (2.4,2.4);
\draw (3,0) .. controls (3,.7) and (1,.6) .. (1,1.1) .. controls (1.2,2.2) and (5,2.1) .. (5,0);
\draw[white,line width=6pt] (0,0) .. controls (0,.7) and (2,.6) .. (2,1.1) .. controls (2,1.8) and (.6,1.7) .. (.6,2.4);
\draw[white,line width=6pt] (1,0) .. controls (1,.7) and (3,.5) .. (3,1.0) .. controls (3,1.4) and (4,1.4) .. (4,0);
\draw (0,0) .. controls (0,.7) and (2,.6) .. (2,1.1) .. controls (2,1.8) and (.6,1.7) .. (.6,2.4);
\draw (1,0) .. controls (1,.7) and (3,.5) .. (3,1.0) .. controls (3,1.4) and (4,1.4) .. (4,0);
\node at (2.5,-.95) {\(D_2(c_{k,k}\ot1_{2m})\)};
\end{scope}
\end{tikzpicture}
\caption{Every line stands for \(m\) strands; \(a_1,a_2\) are the legs of the first \(S\), \(b_1,b_2\) those of the second one}\label{f:commute}
\end{figure}

\begin{proposition}\label{p:existence}
\(\sigma^j(M)'\cap M=\cE_j\) for all \(j\ge0\), and the subfactor \(\sigma(M)\subseteq M\) has the principal graph \(G\).
\end{proposition}

\begin{proof}
The elements \(e_i\) with \(i<j\) commute with \(\sigma^j(M)\) by \eqref{e:rhopower} and \eqref{e:natural}. If \(G\ne A_{h-1}\) and \(j\ge m\), then \(T\) commutes with \(\sigma^m(M)\supseteq\sigma^j(M)\) by Lemma~\ref{l:commute}. By Lemma~\ref{l:generators} these elements generate \(\cE_j\). So \(\cE_j\subseteq\sigma^j(M)'\cap M\) for all \(j\).

For the other inclusion let \(y\in\sigma^j(M)'\cap M\), \(i\ge j\) and \(x\in\cE_{i+1}\). We show that
\begin{equation}\label{e:compact}
\tau(xy)=\tau(\Phi_i(x)y).
\end{equation}
Since the index is less than \(4\), we have \(\sigma(M)'\cap M=\CC\) \cite{Jon83}. If \(w\in\sigma^{i+1}(M)'\cap M\), then the conditional expectation of \(w\) onto \(\sigma^i(M)\) belongs to \(\sigma^{i+1}(M)'\cap\sigma^i(M)=\sigma^i(\sigma(M)'\cap M)=\CC\). As \(e_{i+1}=\sigma^i(e_1)\), it follows that \(\tau(we_{i+1})=\tau(w)\tau(e_{i+1})=\delta^{-1}\tau(w)\). By the first part this holds for \(w=xy\) and for \(w=\Phi_i(x)y\). The element \(e_{i+1}\) commutes with \(y\), and \(e_{i+1}xe_{i+1}=\delta \Phi_i(x)e_{i+1}\). Indeed \(e_{i+1}xe_{i+1}=x'e_{i+1}\) with \(x'=(1_i\ot\ca)(x\ot1)(1_i\ot\cu)\in\cE_i\), and for \(z\in\cE_i\) Lemma~\ref{l:paths} gives \(\tau(zx')=\delta\tau(zx'e_{i+1})=\delta\tau(ze_{i+1}xe_{i+1})=\delta^2\tau(zxe_{i+1})=\delta\tau(zx)\). So
\[
\tau(xy)=\delta\,\tau(xye_{i+1})=\tau(e_{i+1}xe_{i+1}y)=\delta\,\tau(\Phi_i(x)ye_{i+1})=\tau(\Phi_i(x)y).
\]
By \eqref{e:compact} and induction \(\tau(xy)=\tau(\Phi_j(x)y)=\tau(x\Phi_j(y))\) for all \(x\) in the union of the algebras \(\cE_n\). This union is dense in \(M\), and so \(y=\Phi_j(y)\in\cE_j\).

Let \(\Gamma\) be the principal graph of \(\sigma(M)\subseteq M\) and \(\cP\) its system. By Lemma~\ref{l:index} the Coxeter number of \(\Gamma\) is \(h\). For \(j\ge1\) the endomorphism \(\sigma^{j-1}\) carries \(\sigma(M)\subseteq M\) to \(\sigma^j(M)\subseteq\sigma^{j-1}(M)\), and \(M\) is the last algebra of the tower of \(j\) steps over it, by Lemma~\ref{l:index}. So \(\cE_j=\sigma^j(M)'\cap M\cong\cP_+(j,j)\), and hence \(\dim\cE_j=\dim\cP_+(0,2j)\). The dimension of \(\cE_j\) is the number of pairs of paths of length \(j\) from \(*\) with the same end, and this is \(\dim V_{2j}(*)\). As in the proof of Lemma~\ref{l:structure} we get from (F2)
\[
\dim\cP_+(0,2j)=\sum_l\dim\bigl(\TLJ(l,2j)p_l\bigr)\dim H_l^+,\qquad\dim V_{2j}(*)=\sum_l\dim\bigl(\TLJ(l,2j)p_l\bigr)\,m_l .
\]
These numbers are equal for all \(j\). Since \(\TLJ(l,2j)p_l\) is \(0\) for \(l>2j\) and has the dimension \(1\) for \(l=2j\), it follows by induction that \(\dim H_l^+=m_l\) for all even \(l\le h-2\). For \(A_{h-1}\) we have \(m_l=0\) for \(l>0\). So \(\Gamma=G\) by \eqref{e:exponents} and Lemma~\ref{l:graph}.
\end{proof}

\section{The proof of Theorem \ref{thm:A}}\label{sec:proof}

Part (a) is Lemma~\ref{l:graph} together with Proposition~\ref{p:rotation}. The existence in (b) is Proposition~\ref{p:existence}; for the graph \(A_2\), where \(h=3\) and the index is \(1\), we take \(N=M=R\). By Popa's theorem \cite{Pop90} a subfactor of \(R\) with a finite principal graph is determined up to isomorphism by its standard invariant; for a short proof see \cite[Theorem~A]{Cla26}. So Proposition~\ref{p:uniqueness} shows that there is at most one subfactor of \(R\) with the graph \(A_n\) or \(D_{2n}\), and for \(E_6\) and \(E_8\) at most one for each of the two numbers \(A^2\).

Let \(N\subseteq M\) be a subfactor of \(R\) with the graph \(E_6\) or \(E_8\), and let \(A^2\) belong to it by Proposition~\ref{p:transparent}. The identity is a conjugate linear isomorphism of \(M\) onto \(M^c\). It carries \(\cP\) to the system of \(N^c\subseteq M^c\), and it carries \(c_{1,k}\) to \(c^-_{1,k}\). So \(A^{-2}\) belongs to \(N^c\subseteq M^c\). By Proposition~\ref{p:transparent} the number \(A^2\) is determined by the isomorphism class of the subfactor. So \(N\subseteq M\) and \(N^c\subseteq M^c\) are not isomorphic, and by the uniqueness every subfactor of \(R\) with the same graph is isomorphic to one of them. The factor \(M^c\) is hyperfinite, too, and so it is isomorphic to \(R\). \hfill\(\qed\)

\begin{remark}
The proof also gives the numbers of the standard invariants, that is, of the subfactor planar algebras, of index less than \(4\): there is one for each of the graphs \(A_n\) and \(D_{2n}\), and there are two for \(E_6\) and two for \(E_8\). By \(x\mapsto x^*\) the subfactor \(N^c\subseteq M^c\) is isomorphic to the opposite subfactor of \(N\subseteq M\).
\end{remark}

\begin{remark}
By Proposition~\ref{p:rotation} \(\rho^2(S_+)=A^{-2(k+2)}S_+\). This number is \(e^{\mp2\pi i/3}\) for \(E_6\) and \(e^{\mp2\pi i/5}\) for \(E_8\). So the two subfactors with the graph \(E_6\) differ by a third root of unity, and those with the graph \(E_8\) by a fifth root of unity. Jones found these values in \cite[Theorem~4.2.13]{Jon21}; he calls the number the chirality.
\end{remark}

\begin{remark}
The direct sum of the spaces of uncappable vectors in \(V_l(*)\), \(l\ge0\), belongs to an algebra in the braided tensor category \(\TLJ\), and the equation \(c_{k,k}(S\ot S)=S\ot S\) says that this algebra is commutative. In this form the graphs \(A_n\), \(D_{2n}\), \(E_6\) and \(E_8\) appear in the theorem of Kirillov and Ostrik \cite{KiO02}, and the condition that \(k(k+2)/4h\) is an integer is their condition on the twist. They use the eigenvalues \(\lambda_l\) for the graphs \(D_n\) and \(E_7\). Here the calculation with these eigenvalues also takes the place of the conformal inclusions for \(E_6\) and \(E_8\).
\end{remark}

\end{document}